\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,geometry}
\usepackage{fancyhdr,titlesec,tikz,cite}
\usepackage{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\input{glyphtounicode}
\definecolor{navy}{HTML}{13374B}
\definecolor{blueink}{HTML}{146978}
\definecolor{figgrey}{HTML}{566C76}
\definecolor{burnt}{HTML}{993D19}
\hypersetup{colorlinks=true,linkcolor=blueink,citecolor=blueink,urlcolor=blueink,
  pdfauthor={Rui Hao},pdftitle={An Exact Early Exit for Two-Moment Hankel Residual Bounds},
  pdfsubject={Numerical linear algebra and spectral estimation}}
\title{An Exact Early Exit for Two-Moment Hankel Residual Bounds}
\author{Rui Hao}
\date{}
\fancypagestyle{opening}{\fancyhead{}}
\titleformat{\section}{\large\bfseries\color{navy}}{\thesection}{0.65em}{}
\titlespacing*{\section}{0pt}{11pt plus 2pt}{6pt}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rms}[1]{\lVert #1\rVert_{\mathrm{rms}}}
\newcommand{\F}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}\,\nolinkurl{#1}}}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\captionline}[2]{\par\noindent{\small\textbf{\color{navy}#1.}\enspace #2\par}}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\fontsize{21.4}{25.3}\selectfont\bfseries\color{navy}An Exact Early Exit for Two-Moment\\[2pt]
Hankel Residual Bounds\par}
\vspace{13pt}
{\large Rui Hao\par}
\end{center}
\vspace{7pt}
\begingroup\normalsize
\noindent\textbf{Abstract.}\enspace
Computing a lower bound on the optimal spectral residual can be costly
even when the bound is zero. For a Hankel Gram matrix with trace \(T\) and squared
Frobenius norm \(V\), the sharp two-moment lower bound on the squared
rank-\(d\) approximation error vanishes exactly when \(dV\ge T^2\).
We accumulate \(V\) one diagonal at a time. If a partial sum reaches the threshold, the
remaining diagonals can be skipped.
For a four-channel sampling pattern we give a guarded integer
implementation and prove that it preserves the outward-rounded bound.
It matched all 48 reference outputs on 24 synthetic records. On seven
nonempty records with a 64-tone cap, the median time for the two Gram
evaluations fell from 836.902 to 5.088~ms. The complete supplementary
check, including preparation, fell from 1699.096 to 863.237~ms. The
scan remains quadratic in the worst case.
\par\endgroup

\section{A zero lower bound can be expensive}
A feasible sum of tones gives an upper bound on the smallest residual
attainable by any admissible spectrum. A lower bound supplies the other
side of the comparison. In a checker that takes the maximum of several
lower bounds, a branch returning zero cannot improve the result. The
cost of discovering that zero can nevertheless dominate the check.

The setting here is a deterministic postprocessing step for noisy
observations. A Hankel lift turns a sum of tones into a low-rank
matrix, as in structured spectral estimation \cite{chenchi}. The
Eckart--Young theorem \cite{eckart} reduces the relaxed approximation
error to a spectral tail. The trace inequalities of Wolkowicz and
Styan \cite{ws} bound this tail from two moments. We give a
self-contained derivation to identify precisely when those moments
cease to certify any positive error.

\lead{The stopping principle}
For a nonzero positive semidefinite Gram matrix \(G\), the familiar
trace bound on rank \cite{alon} reads
\[
 \rank G\ \ge\ \frac{(\tr G)^2}{\F{G}^2}.
\]
After reading the main diagonal, we know \(T=\tr G\). If \(V_j\) is
the accumulated squared magnitude through lag \(j\), then \(T^2/V_j\)
is an upper bound on \(T^2/V\). Once \(T^2/V_j\le d\), even the
sharpest tail bound based solely on the two moments must vanish.
This turns the rank inequality into a stopping rule for the residual
calculation.

\lead{Computational contribution}
The reference implementation evaluates both moments by structured
matrix identities and exact convolutions. Displacement structure
\cite{kkm}, adjacent-window dot-product updates \cite{stomp} and
wide exact accumulators \cite{kulisch,neal} are established techniques.
We combine a monotone stopping test with a sliding evaluation of the
Gram diagonals, explicit width guards and the reference rounding rule.
This combination preserves the integer returned on every supported
input. Its measured benefit concerns the optional lower-bound check
after a candidate has been selected. The estimator and its stopping
rule are unchanged.

\newpage
\section{From a spectral fit to two rank comparisons}
Let \(K\ge4\) be a cap on the number of tones. Consider the ordered
set of sample indices
\[
 \mathcal M=\{0\le m\le96K+24:\ m\in\mathbb Z,\quad 2\mid m
                  \ \text{or}\ 3\mid m\}.
\]
There are \(h=16K+4\) complete blocks of length six, with offsets
\((r_0,r_1,r_2,r_3)=(0,2,3,4)\), followed by \(6h\).
Thus \(N=|\mathcal M|=4h+1=64K+17\). Write
\(\rms{z}^2=N^{-1}\sum_{m\in\mathcal M}|z_m|^2\).
For \(0\le s\le K\) a candidate has the form
\begin{equation}
 X_m=\sum_{\nu=1}^{s}a_\nu
            \exp\!\left(\frac{2\pi\mathrm i m x_\nu}{6K}\right).
 \label{eq:signal}
\end{equation}
The test class \(\mathcal C_K\) includes the empty sum. Nonempty
spectra have ordered \(x_\nu\in[0,4K-1]\) with consecutive gaps at
least \((4K-1)/(4K)\), nonzero complex amplitudes and
\(\max_\nu|a_\nu|\le2\min_\nu|a_\nu|\). The rank argument applies
even without the gap and amplitude restrictions.

\lead{Observation and candidate errors}
Let \(Y\) denote the noisy data before quantization and let
\(R_*=\inf_{X\in\mathcal C_K}\rms{Y-X}\).
The observed \(Y_q\) satisfies \(\rms{Y-Y_q}\le\eta\). Rounding each
component to the nearest multiple of \(2^{-20}\) gives
\(\eta=\sqrt{2}\,2^{-21}\) in the absence of clipping. For a feasible
\(n\)-tone output \(X_{\mathrm c}\), assume a separately certified synthesis
\(\widehat X_{\mathrm c}\) with \(\rms{X_{\mathrm c}-\widehat X_{\mathrm c}}\le\beta\).
For example, \(\rms{Y_q-\widehat X_{\mathrm c}}+\beta+\eta\) bounds the
candidate residual from above. Our lower bound takes \(\beta\) as
an input and makes no distributional assumption on the noise.

\lead{The lift}
Set \(L=h/2=8K+2\), \(R=h-L+1=L+1\). Write \(z_{t,a}=z_{6t+r_a}\)
for \(0\le t<h\). Define the \(4R\times L\) stack
\begin{equation}
 H(z)_{(a,t),i}=z_{t+i,a},\qquad
 0\le a<4,\quad 0\le t<R,\quad 0\le i<L .
 \label{eq:lift}
\end{equation}
The contribution of tone \(\nu\) in row \((a,t)\) and column
\(i\) factors as
\[
 \underbrace{a_\nu\exp\!\left(\frac{2\pi\mathrm i(6t+r_a)x_\nu}{6K}\right)}
   _{\text{row factor}}\,
 \underbrace{\left(\exp(2\pi\mathrm i x_\nu/K)\right)^i}
   _{\text{column factor}} .
\]
Consequently \(\rank H(X)\le s\). For each column, a given sample
appears at most once. Summing over \(L\) columns gives
\(\F{H(z)}^2\le NL\rms{z}^2\). The last sample is absent from \(H\)
and remains in the RMS normalization.

\begin{lemma}\label{lem:transfer}
Write \(E_d(z)=\min_{\rank A\le d}\F{H(z)-A}^2\). Then
\begin{equation}
 R_*\ge\left[\sqrt{E_d(z)/(NL)}-e-\eta\right]_+,\qquad
 (z,d,e)\in\{(Y_q,K,0),(Y_q-\widehat X_{\mathrm c},K+n,\beta)\},
 \label{eq:transfer}
\end{equation}
where \([u]_+=\max(0,u)\).
\end{lemma}
\begin{proof}
For any legal \(X\), choose \(W=X\) or \(W=X-X_{\mathrm c}\), respectively.
Then \(\rank H(W)\le d\), and
\(\sqrt{E_d(z)/(NL)}\le\rms{z-W}\le\rms{Y-X}+\eta+e\).
Take the infimum. The second comparison uses the exact \(X_{\mathrm c}\)
in \(W\), so rounding its synthesis requires no rank assumption.
\end{proof}

\newpage
\section{The exact zero criterion}
Let \(G=H(z)^*H(z)\) have eigenvalues
\(\lambda_1\ge\cdots\ge\lambda_L\ge0\). Its two moments are
\(T=\tr G\) and \(V=\tr(G^2)=\F{G}^2\). The inequalities
\(T^2/L\le V\le T^2\) follow from Cauchy--Schwarz and nonnegativity.
By Eckart--Young \cite{eckart}, \(E_d(z)=T-\sum_{i=1}^d\lambda_i\).
For \(d=0\) the error is \(T\), and for \(d\ge L\) it is zero.

\begin{theorem}[Moment bound and sharpness]\label{thm:moments}
For \(1\le d<L\) define
\begin{equation}
 A_d=\frac{dT+\sqrt{d(L-d)(LV-T^2)}}{L},
 \qquad F_d(T,V)=[T-A_d]_+ .
 \label{eq:moment}
\end{equation}
Then \(E_d(z)\ge F_d(T,V)\), and \(F_d(T,V)=0\) if and only if
\(dV\ge T^2\). Among all positive semidefinite matrices of order
\(L\) with these moments, the minimum tail sum equals \(F_d(T,V)\).
\end{theorem}
\begin{proof}
Put \(\mu=T/L\), let \(u\) be the indicator of the first \(d\)
coordinates and let \(\mathbf1\) be the all-ones vector. The centered
trace bound \cite{ws} follows directly from
\[
 \sum_{i=1}^d\lambda_i-d\mu
 =\langle u-(d/L)\mathbf1,\lambda-\mu\mathbf1\rangle
 \le\sqrt{\frac{d(L-d)}{L}}\sqrt{V-\frac{T^2}{L}} .
\]
The tail is nonnegative. Also \(A_d\ge T\) precisely when the
radical in \eqref{eq:moment} is at least \((L-d)T\).
Both quantities are nonnegative. Their squares satisfy
\begin{equation}
 d(L-d)(LV-T^2)-(L-d)^2T^2=L(L-d)(dV-T^2).
 \label{eq:sign}
\end{equation}

For sharpness, the zero trace case is immediate. If \(dV<T^2\),
assign the first \(d\) eigenvalues the value \(A_d/d\) and the
others \((T-A_d)/(L-d)\). Both values are nonnegative, they are
ordered, and direct substitution gives sum \(T\) and squared sum \(V\).
If \(dV\ge T^2\), interpolate linearly between the spectrum uniform
on its first \(d\) entries with sum \(T\) and the spectrum
\((T,0,\ldots,0)\). The squared sum varies continuously from
\(T^2/d\) to \(T^2\), with tail zero throughout.
\end{proof}

\noindent
Sharpness here concerns unrestricted positive semidefinite matrices.
A Hankel constraint or an additional spectral restriction may exclude
the extremizers. In particular, a zero bound leaves the actual
residual undetermined. For example, the spectra \((3,3,0)\)
and \((4,1,1)\) both give \(T=6\) and \(V=18\). For \(d=2\) the
moment test gives zero for both, although the second tail equals one.

\begin{proposition}[Partial diagonals]\label{prop:partial}
Fix \(1\le d<L\). For \(0\le j<L\), define
\begin{equation}
 V_j=\sum_{i=0}^{L-1}|G_{ii}|^2+
 2\sum_{\ell=1}^{j}\sum_{i=0}^{L-1-\ell}|G_{i,i+\ell}|^2 .
 \label{eq:partial}
\end{equation}
As soon as \(dV_j\ge T^2\), the final two-moment bound is zero.
\end{proposition}
\begin{proof}
Hermitian symmetry gives \(V_0\le\cdots\le V_{L-1}=V\).
Thus \(dV\ge dV_j\ge T^2\), and Theorem~\ref{thm:moments} applies.
\end{proof}

\newpage
\section{A diagonal scan with outward rounding}
For each nonnegative lag \(\ell<L\), form the sequence
\[
 p^{(\ell)}_t=\sum_{a=0}^3\overline{z_{t,a}}\,z_{t+\ell,a},
 \quad 0\le t<h-\ell .
\]
Equation~\eqref{eq:lift} gives a length-\(R\) window along the diagonal,
\begin{align}
 g_i^{(\ell)}=G_{i,i+\ell}
     &=\sum_{t=i}^{i+R-1}p^{(\ell)}_t,\quad 0\le i<L-\ell ,
      \label{eq:window}\\
 g_{i+1}^{(\ell)}&=g_i^{(\ell)}-p^{(\ell)}_i+p^{(\ell)}_{i+R},
       \quad 0\le i<L-\ell-1 .
      \label{eq:slide}
\end{align}
The recurrence is the complex multichannel version of the sliding
dot product used in time-series joins \cite{stomp}. The main diagonal
supplies all of \(T\) before the first test.

\medskip
\noindent\begin{minipage}{\linewidth}
\hrule\smallskip
\noindent\textbf{Algorithm 1.}\enspace Exact scan for \(1\le d<L\) on integer components
\smallskip\hrule\smallskip
\renewcommand{\arraystretch}{1.07}
\begin{tabular}{@{}r@{\hspace{1em}}l@{}}
1 & Set \(T\gets0\), \(V_{\rm seen}\gets0\).\\
2 & \textbf{For} \(\ell=0,\ldots,L-1\) \textbf{do}\\
3 & \quad Build \(p^{(\ell)}\) and the first window in \eqref{eq:window}.\\
4 & \quad Scan the windows by \eqref{eq:slide}, accumulating \(S=\sum_i|g_i^{(\ell)}|^2\).\\
5 & \quad If \(\ell=0\), set \(T\gets\sum_i g_i^{(0)}\) and \(V_{\rm seen}\gets S\).\\
6 & \quad Otherwise set \(V_{\rm seen}\gets V_{\rm seen}+2S\).\\
7 & \quad If \(dV_{\rm seen}\ge T^2\), return zero.\\
8 & Restore the original scale and round the full moments by \eqref{eq:round}.\\
\end{tabular}
\smallskip\hrule
\end{minipage}

\lead{Integer certificate}
Use \(D=2^{32}\) input ticks and \(Q=2^{60}\) output ticks per
unit. For integer \(Dz\), let \(T_D=D^2T\), \(V_D=D^4V\).
On a completed scan compute, with unbounded integers,
\begin{equation}
 \begin{aligned}
 b&=\ceil{\sqrt{d(L-d)(LV_D-T_D^2)}},\qquad
 C_d=\ceil{\frac{dT_D+b}{L}},\\
 J&=\floor{\sqrt{\floor{\frac{[T_D-C_d]_+(Q/D)^2}{NL}}}} .
 \end{aligned}
 \label{eq:round}
\end{equation}
An integer square root and a perfect-square test implement both
rounding directions. Since \(C_d\ge D^2 A_d\), we have
\(J/Q\le\sqrt{F_d(T,V)/(NL)}\).
The branch contributes
\begin{equation}
 B_G=\frac{[J-\ceil{Qe}-\ceil{Q\eta}]_+}{Q}\le R_* .
 \label{eq:deduct}
\end{equation}
Proposition~\ref{prop:partial} implies \(C_d\ge T_D\) on any early
exit. Hence the full evaluation would give the same integer \(J=0\).
A zero after rounding or the error deductions need not imply a threshold crossing.
If the test never fires, the last diagonal supplies the full \(V_D\).
Thus both paths return the reference integer. In particular the
input correction is applied once, after converting the bound back to
the units of the noisy observations.

\newpage
\section{A bounded implementation and its fallback}
The fast path handles signed 64-bit input pairs in an \(N\times2\)
array. It uses one validated common shift \(s\). For quantized data
the implementation checks divisibility of every component of \(Dz\)
by \(2^{12}\) and takes \(s=12\). For the synthesized residual it takes
\(s=0\). All bounds below apply to the working integers \(Dz/2^s\).
This removes redundant low bits without introducing a rounding step.
For a common scale factor \(c\), the quadratic and quartic homogeneities
give
\[
    \tr G(cz)=|c|^2\tr G(z),\qquad
    \F{G(cz)}^2=|c|^4\F{G(z)}^2 .
\]
The second identity also holds for a fixed subset of entries. Thus
both sides of the stopping comparison scale by the same fourth power.

\begin{proposition}[Width guarantee]\label{prop:width}
Suppose \(4\le K\le64\), \(0\le d<L\), and every working real and
imaginary component belongs to \([-C,C]\), \(C=2^{43}\).
Signed 128-bit arithmetic suffices for the products, window updates
and trace. Unsigned 256-bit arithmetic suffices for the squared
magnitudes, the partial energies and both sides of the stopping test.
\end{proposition}
\begin{proof}
Here \(L\le514\) and \(R\le515\). Each real or imaginary component
of \(p_t^{(\ell)}\) contains eight real products, hence has magnitude
at most \(8C^2=2^{89}\). Widening precedes multiplication.
A window component has magnitude below \(2^{99}\), a difference of
entering and leaving terms has magnitude at most \(2^{90}\), and the
update stays below \(2^{100}\) in magnitude. In working units,
\[
 0\le T_{\rm w}\le514\cdot515\cdot 8C^2<2^{108},\qquad
 0\le V_{j,\rm w}\le V_{\rm w}\le T_{\rm w}^2<2^{216}.
\]
Every accumulated square is nonnegative and \(dV_{j,\rm w}<2^{226}\).

For a square, split the magnitude as \(a+2^{64}b\), with
\(a<2^{64}\) and \(b<2^{44}\). The terms \(a^2,2ab,b^2\) each fit
in 128 unsigned bits. The implementation keeps both halves of the
shifted cross term and propagates the carry from the low half.
Multiplication by \(d\) processes two low 64-bit words and the upper
128 bits with carries. The product bound above ensures the last
carry fits. This also covers the square of the trace.
\end{proof}

\lead{Checks at the interface}
The range test uses ordered comparisons, so the most negative
signed input requires no negation. It includes the unused last
sample. Unbounded arithmetic restores \(T_D=2^{2s}T_{\rm w}\) and
\(V_{j,D}=2^{4s}V_{j,\rm w}\), checks the stopping comparison again
and verifies \(V_{j,D}\le T_D^2\). A complete scan also requires
\(LV_D\ge T_D^2\). A missing fast backend, \(K>64\), a failed
divisibility or range test, or a failed consistency check routes a
valid input to the original arbitrary-precision evaluator. Malformed
arrays, \(K<4\) and negative ranks are rejected. For \(d\ge L\) the
bound is trivially zero. The fallback receives the original
integer pairs without rescaling. The surrounding checker retains its
separate input validation, feasibility test and synthesis-error
allowance, including its rejection of invalid quantized observations.

\lead{Cost}
A scan ending at lag \(j\) takes \(O((j+1)K)\) arithmetic operations
and \(O(K)\) temporary words. At lag \(\ell\) it builds \(h-\ell\)
products of four-component vectors and visits \(L-\ell\) windows.
The complete scan therefore takes \(\Theta(K^2)\) operations. These counts describe the scan. The width
guarantee has a finite domain and the fallback has a separate cost.

\newpage
\section{Reproducible examples and a boundary case}
The examples below separate a provably uninformative branch from one
that contributes a positive error bound. Set \(K=d=4\), so \(L=34\),
\(R=35\) and \(N=273\). Use exact unit samples on the quantization
grid and evaluate the data branch with \(e=0\).

\lead{A constant sequence}
For \(z_m=1\) every Gram entry equals \(4R\). Thus \(T=4RL\) and
\begin{equation}
 V_j=(4R)^2\{L+2jL-j(j+1)\}.
 \label{eq:constant}
\end{equation}
The bracket must reach \(L^2/d=289\). It equals 286 at lag 4
and 344 at lag 5. The scan returns zero after six diagonals out of
34. This signal is a single zero-frequency tone.

\lead{A single impulse}
Set \(z_{L-1,0}=1\) in the block notation of \eqref{eq:lift}, with
all other samples zero. Every column of \(H\) contains a single one
in a different row. Hence \(G=I_L\), \(T=V_j=L\) and
\(dV_j/T^2=d/L<1\) throughout. All diagonals are needed by the
scan. The exact rank tail is \(L-d\), and the lower bound before
rounding and the input correction is \(\sqrt{(L-d)/(NL)}\).
The impulse is an observation used to test the bound and need not
belong to the comparison class.

\begin{center}
\begin{tikzpicture}[x=1.39cm,y=2.22cm,font=\small\sffamily]
\foreach \y/\t in {0/0,0.5/0.5,1/1.0,1.5/1.5}{
  \draw[black!13,line width=.45pt] (0,\y)--(8,\y);
  \node[left,text=figgrey] at (-.06,\y) {\t};
}
\draw[figgrey] (0,1.83)--(0,0)--(8,0);
\draw[burnt,thick,dashed] (0,1)--(8,1);
\node[above right,text=burnt] at (.05,1.005) {zero threshold};
\draw[blueink,very thick] plot[domain=0:5,samples=6] (\x,{4*(34+68*\x-\x*(\x+1))/1156});
\draw[blueink,thick,densely dotted] plot[domain=5:8,samples=4] (\x,{4*(34+68*\x-\x*(\x+1))/1156});
\draw[navy,thick] (0,{4/34})--(8,{4/34});
\foreach \j in {0,...,8}{
  \node[below,text=figgrey] at (\j,-.03) {\j};
  \fill[navy] (\j-.034,{4/34-.021}) rectangle (\j+.034,{4/34+.021});
}
\foreach \j in {0,...,5}{
  \fill[blueink] (\j,{4*(34+68*\j-\j*(\j+1))/1156}) circle (1.65pt);
}
\draw[blueink,line width=.75pt] (5,{4*344/1156}) circle (3.5pt);
\node[above left,text=blueink] at (4.98,1.23) {constant, first exit};
\node[above,text=navy] at (6.5,{4/34+.02}) {impulse};
\node[rotate=90,text=navy] at (-.89,.94) {\(d V_j/T^2\)};
\node[text=navy] at (4,-.48) {lag \(j\)};
\end{tikzpicture}
\end{center}
\captionline{Figure 1}{The first nine lags of the two synthetic examples. The dotted
continuation uses the closed form \eqref{eq:constant} after the constant
sequence has already triggered the test. The impulse stays below the
threshold through lag 33.}

\lead{Equality and a one-tick perturbation}
An impulse at \(z_{d-1,0}\) instead gives \(G=\operatorname{diag}(I_d,0)\).
The test fires at lag zero by equality. Now add a single quantization
step \(2^{-20}\) at \(z_{L-1,1}\). The channels occupy disjoint rows,
so the new Gram matrix is \(G+uI_L\) with \(u=2^{-40}\). For the new
moments,
\[
 T^2-dV=(L-d)(2du+Lu^2)>0,\qquad F_d=(L-d)u .
\]
The scan runs to completion and gives \(J=62\,508\,585\,567>0\).
The input allowance \(\ceil{Q\eta}=777\,472\,127\,994\) still reduces
the contribution in \eqref{eq:deduct} to zero.

\lead{Independent replay}
A separate synthetic replay constructs all four inputs from these definitions. It
compares a direct Gram calculation with a sliding scan using exact
integer arithmetic and checks the outward rounding against the
closed forms. A separate small C++ implementation exercises the
width guards and the carry arithmetic. These examples require no
archived data and provide a correctness check independent of the
timings below.

\newpage
\section{Paired evaluation on synthetic records}
The archived benchmark contains eight generated records at each
\(K\in\{4,16,64\}\), with six full spectra, one lower-amplitude
diagnostic with \(K/2\) lines and one empty spectrum per cap.
The 24 records contain 43,416 complex samples. The generator uses clean sums of tones as well as perturbations
that include coherent interference. All residuals use units in which the target noise
scale is one. The synthesis allowance passed to the Gram branch was
\(\beta=n2^{-29}\).

\lead{Comparator and protocol}
The reference evaluator (version 2) uses displacement identities,
signed Kronecker
substitution for convolution, GMP integer multiplication and Python
orchestration. The replacement uses compiled C++ for the scan and the
same integer postprocessing. Three further bounds remain active,
based on a Toeplitz matrix, a Fourier embedding and a projection at
the candidate. Each run evaluates all four branches. Both versions
use the same stored candidates and data.

The recorded runs used a single pinned logical CPU on an Intel Xeon
Platinum 8573C under x86-64 Linux, CPython 3.12.16, NumPy 2.3.5
and G++ 14.2.0. Numerical libraries ran single-threaded. The harness
cleared the cached roots of unity before each call and alternated
which version ran first. All runs were retained. There were three
pairs for each nonempty \(K=64\) record and one pair for each of
the other 17 records, giving 76 calls. Compilation, disk input and
offline checks were outside the timer.

\medskip
\captionline{Table 1}{Per-record medians in ms at \(K=64\), ordered by the last
data lag. Columns \(j_y,j_r\) give the last data and residual lags.
Lag 513 means a complete scan. Each Gram time covers both inputs.}
\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}crrr rrrr@{}}
\toprule
 & &\multicolumn{2}{c}{Last lag}&\multicolumn{2}{c}{Gram pair}&\multicolumn{2}{c}{Four bounds}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}\cmidrule(l){7-8}
Case & \(n\) & \(j_y\) & \(j_r\) & Reference & Scan & Reference & Scan\\
\midrule
A & 32 & 118 & 3 & 808.209 & 2.732 & 1636.745 & 863.435 \\
B & 64 & 144 & 2 & 874.481 & 3.326 & 1685.082 & 816.146 \\
C & 64 & 258 & 1 & 865.363 & 5.088 & 1743.889 & 824.288 \\
D & 64 & 264 & 513 & 779.954 & 10.257 & 1638.423 & 814.837 \\
E & 64 & 267 & 2 & 814.613 & 4.762 & 1633.792 & 845.894 \\
F & 64 & 271 & 513 & 1036.300 & 12.590 & 1867.413 & 935.607 \\
G & 64 & 322 & 2 & 836.902 & 5.715 & 1770.954 & 896.738 \\
\bottomrule
\end{tabular*}
\end{center}
\captionline{Table 2}{Medians across the seven per-record medians. The fraction is
the ratio of column medians. Each row was faster on all seven records.}
\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Timed scope & Reference (ms) & Scan (ms) & Fraction of reference\\
\midrule
Gram pair & 836.902 & 5.088 & 0.608\%\\
Four bounds & 1685.082 & 845.894 & 50.20\%\\
With preparation & 1699.096 & 863.237 & 50.81\%\\
\bottomrule
\end{tabular*}
\end{center}
\noindent
The four-bound timer sums the two evaluation intervals within each
call. The inclusive timer spans both stages, including the separate
candidate preparations, synthesis and combination of bounds. It
excludes candidate search. The tables summarize the original paired
log. A second check recomputed the statistics from that log.

\newpage
\linespread{1}\selectfont
\section{Correctness checks and scope}
The data and residual calls reproduced all 48 reference integers,
including when early exit was disabled. An independent integer
prefix-sum computation checked both moments and the first crossing.
All 24 data calls and 18 residual calls stopped early, skipping
7,176 of 10,848 diagonals. Of the six complete residual scans, three
gave positive Gram bounds after both corrections. In the optimized
and undefined-behavior-sanitized builds, each set of 164 boundary
checks included 20 fallbacks and 67 full moment comparisons. Six
additional invalid-input groups per build preserved their rejection
types.

\lead{Effect on certification}
Let \(B\) be the largest valid lower bound and \(U\) a certified
upper bound for \(R_{\rm out}=\rms{Y-X_{\mathrm c}}\). Then \(U-B\le\delta\)
certifies \(R_{\rm out}\le R_*+\delta\). With \(B>0\), \(U\le\alpha B\)
certifies \(R_{\rm out}\le\alpha R_*\). The combined checker retained
15 positive lower bounds and four additive certificates at
\(\delta=0.1\). Its one success at \(\alpha=1.1\) used the projection
branch and had \(U/B<1.098289\). In another case a positive lower bound and a better feasible fit
showed \(R_{\rm out}/R_*\ge1.191658\). All 22 target tests on that case remained uncertified across integer
and rational representations. They used additive tolerances
\(1/9,1/35\) or factors \(12/11,18/17\).
The unchanged candidate checker reproduced all 43 decisions over
77,787 sample positions and all first-acceptance indices. This last check
tests isolation of the solver from the optional bounds.

\lead{Interpretation and availability}
The paired comparison measures the combined change in algorithm,
arithmetic and implementation language. It does not isolate the
effect of skipping diagonals. It provides no physical validation or
general speed guarantee. A separate reproducibility package held by the author contains synthetic examples and de-identified timing summaries; it is not part of this deposit. The original generated
arrays, candidate histories and production software remain private.
The examples check the formulas. Reproducing the original timings
requires the private materials.

\lead{AI assistance}
OpenAI's ChatGPT and Codex assisted with the derivations and proof
checks, software implementation and tests, reference checks and
manuscript preparation. The author has confirmed this disclosure and has understood portions of the mathematical argument; no claim of complete human verification is made.
\begingroup
\small
\let\oldbib\thebibliography
\renewcommand{\thebibliography}[1]{\oldbib{#1}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\bibliographystyle{unsrt}
\bibliography{references}
\endgroup
\end{document}